\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bounded moments of Cassels pairing kernels in a prime-parameter family of elliptic curves},pdfauthor={Meng Tong}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\E}{\mathbb E}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\title[Moments of Cassels pairing kernels]{Bounded moments of Cassels pairing kernels in a prime-parameter family of elliptic curves}
\author{Meng Tong}
\date{}
\begin{document}
\begin{abstract}
Fix a positive integer $h$. For $E_{p,h}\colon y^2=x(x+p)(x+p+h)$
as $p$ runs over primes away from $2h$, we bound every
fixed positive moment of the size of the radical of the Cassels pairing
on the pure two-Selmer group. This size equals the quotient of the
orders of the four- and two-Selmer groups. No squarefreeness condition
is imposed on $p+h$. We deduce bounds for every fixed exponential
moment of the Mordell--Weil rank and every positive moment of the
two-Selmer size on a two-isogenous family. On the latter family
the two-Selmer size equals twice the radical size for a density-one
set of primes, and for every odd prime when $h=1$.
For several distinct fixed
shifts evaluated at the same prime, the normalized ranks of the pairings
converge jointly, with all mixed moments, to independent standard
normal variables. The proof combines a space of divisors of bounded
codimension, ray characters over varying multiquadratic fields and
a signed recursion for alternating forms.
\end{abstract}
\maketitle

\section{Introduction}
Let $p$ be a prime with $p\nmid 2h$, put $m=p+h$, and write
$E=E_{p,h}$ as in the abstract. For an elliptic curve $A/\Q$ put
$S_j(A)=\Sel_j(A/\Q)$. Write $V_p$ for $S_2(E)$ modulo the Kummer
image of the rational torsion subgroup. Let $B_p$ be its Cassels
pairing in additive notation over $\F_2$, and put
\[
 Z_h(p)=|\rad B_p|,\qquad R_h(p)=\operatorname{rank}_{\F_2} B_p .
\]
The dimension available for this pairing grows with the number of
distinct prime divisors of $m$ splitting in $\Q(\sqrt{-h})$. The question
is how much of that space lifts through the next descent.

\begin{thm}\label{main}
For every fixed positive integer $h$ and fixed real $k>0$,
\[
 \sum_{\substack{p\le X\\p\nmid 2h}} Z_h(p)^k\ll_{h,k}\pi(X).
\]
There is no squarefreeness restriction on $p+h$.
\end{thm}

\subsection*{The statistic}
Write $I$ for the image of $S_4(E)\to S_2(E)$ induced by
$[2]\colon E[4]\to E[2]$. The radical is $I$ modulo the Kummer
image of $E(\Q)[2^\infty]$.
Indeed the explicit pairing agrees with the pullback of the Cassels--Tate
pairing \cite[Theorem 5.2]{FSS}. On the finite quotient of
$\Sha(E)[2^\infty]$ by its divisible part, the annihilator of the
two-torsion is twice the group by perfect duality. Thus a class in
$\Sha(E)[2]$ in this annihilator lifts from $\Sha(E)[4]$, since the
divisible part also lifts. The Kummer sequences give the assertion,
as rational points lift as well.

In fact on each curve
\begin{equation}\label{ratio}
                    Z_h(p)=\frac{|S_4(E)|}{|S_2(E)|}.
\end{equation}
No nonzero rational two-torsion point is twice a rational point.
For the root $0$ the Kummer coordinate $p$ is nonsquare, and at each
other root there is a negative coordinate. Hence $E[4](\Q)=E[2](\Q)$.
The sequence of Galois modules $E[2]\to E[4]\to E[2]$ gives
\[
 0\longrightarrow E[2](\Q)/2E[4](\Q)\longrightarrow S_2(E)
 \longrightarrow S_4(E)\longrightarrow I\longrightarrow0.
\]
Exactness at $S_4$ follows because a preimage in $H^1(\Q,E[2])$
has the same local images in $H^1(\Q_v,E)$ as the original class.
The first group has order four, as does the torsion image in $I$.
The two factors cancel, giving \eqref{ratio}.

The Kummer sequences also give
\[
 \operatorname{rank} E(\Q)\le
 s_2(E):=\operatorname{corank}_{\Z_2}\Sel_{2^\infty}(E/\Q)
 \le \log_2 Z_h(p).
\]
Indeed the rank and the corank of the divisible part of $\Sha(E)[2^\infty]$
both contribute to the dimension of the radical. Thus the proportion
with $s_2(E)\ge j$ is $O_{h,k}(2^{-kj})$ for every fixed $k>0$.
We claim no uniformity in $h,k$ or effective constant. For integer
$k$ the first sieve layer alone costs a factor $2^{kc_0}$ with
$c_0=\lceil10^9\,2^k\rceil$. The later layers in
Section~\ref{recursion}.3 can cost much more, since the term
$-\delta c\log c/8$ dominates $kc\log 2$ only for
$\log c>8k\log 2/\delta$, where $\delta=10^{-7}2^{-k}$.
For a fixed list of shifts, bounded mixed positive moments of the
$Z_h$ follow by H\"older's inequality.

\begin{cor}\label{normal}
For distinct fixed positive integers $h_1,\ldots,h_r$ and uniform
primes $p\le X$ away from $2\prod h_i$, put $B=\log\log X$. Then
\[
 \left(\frac{R_{h_i}(p)-B/2}{\sqrt{B/2}}\right)_{1\le i\le r}
 \ \Longrightarrow\ \mathcal N(0,I_r)
\]
with convergence of every fixed mixed moment. Moreover
$\E R_{h_i}=B/2+O_{\mathbf h}(1)$ and
$\operatorname{Cov}(R_{h_i},R_{h_j})=\delta_{ij} B/2+O_{\mathbf h}(\sqrt B)$.
\end{cor}

\begin{cor}\label{isog}
Let $D_{p,h}$ be the quotient of $E_{p,h}$ by the subgroup generated
by $(-p,0)$ and put $Y_h(p)=|S_2(D_{p,h})|/2$. For every $p\nmid 2h$,
\[
  Y_h(p)=4^{j}Z_h(p),\qquad 0\le j=j_h(p)\le\omega(h),
\]
where $j$ is an integer and $\omega$ counts distinct prime factors.
In particular $Y_1(p)=Z_1(p)$ for every odd prime $p$.

Let $\mathbb P_X$ and $\E_X$ refer to uniform primes $p\le X$ with
$p\nmid 2h$. For fixed $h$, $k>0$ and $0<\eta<1/4$,
\[
 \mathbb P_X(j_h(p)>0)\ll_h(\log X)^{-1/4},\qquad
 0\le \E_X\bigl(Y_h(p)^k-Z_h(p)^k\bigr)
       \ll_{h,k,\eta}(\log X)^{-1/4+\eta}.
\]
Thus all fixed positive moments of $|S_2(D_{p,h})|$ are bounded.
\end{cor}

Thus for almost all prime parameters, and for every odd prime when
$h=1$, a two-descent on the quotient recovers the size of the pure
four-descent image on $E_{p,h}$. This comparison concerns orders
only and asserts no group isomorphism.

\subsection*{Comparison with earlier work}
Setting $z=x+m$ gives $y^2=z(z-h)(z-m)$. For the last root varying
over integers, Yu \cite[Theorem 1.1]{Yu} bounded the first moment
of the two-Selmer size for nonsquare $h$ (take $a=-h$, $b=-m$).
Koymans and Smith \cite[Example 7.3 and Table 3]{KS} determine the
order of all fixed positive moments in the integer family with
$b=h$, $u=m$. Restricting an $O_h(X)$ sum to $m-h$ prime by positivity
alone would give an $O_h(\log X)$ mean. On our prime sample $|S_2(E)|$
itself tends to infinity in probability by Corollary~\ref{normal}.
We control the image from four-descent.

For a more precise comparison, in the notation of \cite[(2.2)]{KS},
\[
  2^{a(m)}\ll_h T_{\rm bnd}(E[2])\le |S_2(E)|\ll_h 2^{a(m)},
\]
where $a(m)$ is the split prime count of Section~\ref{local}.
Indeed take the constant line giving triples $(u,1,u)$ in local
cohomology. By the calculation in Lemma~\ref{dimension}, the local
intersection has order four at the counted primes and two at the other
odd divisors of $m$ outside a fixed finite set. The corresponding local
ratios are two and one. Good primes away from two give one, and the
remaining places, including $p$, cost only a bounded factor.
Thus the normalized two-Selmer size here is already bounded by the
first descent. On the isogenous curves the two-torsion field
$\Q(\sqrt{-ph})$ varies, so the constant-module setting of
\cite[Theorem 6.4]{KS} does not apply directly.

For exponential rank moments in polynomial twist families see
\cite[Theorem 1.1]{KPS} and \cite[Theorem 1.4]{KS}. Here
$j(E)=256(p^2+ph+h^2)^3/(h^2p^2m^2)$ varies. Related normal laws
in quadratic twist families concern two-isogeny Selmer groups
\cite{XZ} and two-Selmer groups after quadratic extension
\cite[Theorem 1.1]{MP}. The additive prime-factor
counts in Corollary~\ref{normal} fit the multivariate Erd\H{o}s--Kac
framework of \cite[Theorem 2.1]{ELS}. We give a direct moment argument
and use the radical estimate to transfer it to the ranks of the
pairings. These results leave open the limiting law of the radical
and the proportion of curves of Mordell--Weil rank zero.

\subsection*{Strategy}
The key issue in raising the moment order is that the old pairing
already depends on the very prime being averaged. We expand each
old radical condition by orthogonality. A single new divisor then
provides a character which stays nontrivial after combining all old
conditions in one field. Only the numerical part of the recursion
will be averaged over independent divisibility indicators.

\section{Divisor classes and the local pairing}\label{local}
Write $h=h_0t^2$ with $h_0$ squarefree and $K=\Q(\sqrt{-h_0})$.
Choose one integral ideal $J$ in each class of $K$. Exclude the primes
up to five and those dividing $2h$ or any $\Nm J$. Call the remaining
primes $q$ with $(-h/q)=1$ split primes, and fix one prime $\mathfrak q$
above each in $K$. For a squarefree product $D$ of split primes let
$\mathcal V(D)$ be the kernel on the binary space of divisors of $D$ of the homomorphism
\[
 q\longmapsto\left([\mathfrak q]\bmod 2\Cl(K),
           ([q]_\ell)_{\ell\mid 2h}\right)
 \quad\text{in}\quad \Cl(K)/2\Cl(K)\times
 \prod_{\ell\mid2h}\Q_\ell^\times/\Q_\ell^{\times2}.
\]
Its codimension is bounded by a constant $c_h$. Call its members
admissible. In particular $d\in \mathcal V(d)$ means that the product of
all primes dividing $d$ is itself admissible. Every admissible
divisor is $1\bmod8$. We use multiplication of squareclasses
for vector addition. Write $a(m)$ for the number of distinct split primes dividing $m$.

\begin{lem}\label{dimension}
We have $\dim V_p=a(m)+O_h(1)$. For $D\mid m$ as above, the classes
$L_b=(b,1,b)$ for $b\in \mathcal V(D)$ give a linear map into $V_p$.
\end{lem}
\begin{proof}
Use the Kummer coordinates $x,x+p,x+m$ with product square, replacing
a zero coordinate by the product of the other two. At $2$ we only
use that the local squareclass group has fixed order. Thus when $h$
is odd the factor $2\mid m$ costs a bounded number of dimensions,
regardless of $v_2(m)$. Outside $2hpm$
all valuations are even by good reduction. At odd $q\mid m$ the
second class is a unit. If $x$ has negative valuation all three classes
agree and are trivial. If $x$ is a unit the first and third agree,
so the second is trivial. For positive valuation the second class
is $-h$. Consequently at split primes the image consists of all
$(u,1,u)$, since the odd local Kummer image has order four by full
two-torsion and the open pro-$q$ subgroup. At inert primes a nontrivial
second class forces $v_q(x)\ge v_q(m)$, since otherwise $x(x+m)$ is
square. Then the first valuation has parity $v_q(m)$ by the product
condition, also when $v_q(x)=v_q(m)$. A trivial second class forces
even first valuation. Root points satisfy the same rules by continuity.
Thus the second global class has $O_h(1)$ bits, supported at the sign,
$2h$ and $p$. Given it, the first has at most $a(m)+O_h(1)$ free bits.

For $b\in \mathcal V(D)$ the congruence $b\equiv1\bmod 8$ and $p\equiv-h\bmod b$ give $(b/p)=(p/b)=(-h/b)=1$. Hence $L_b$
is locally trivial at $p$, infinity and primes dividing $2h$.
At inert divisors of $m$ it is an unramified pair with second class
trivial. Such pairs occur since the necessary conditions just proved
allow at most four pairs and the local image has order four.
All remaining conditions follow from the split and good cases.
Take $D$ the product of all split divisors. Before quotienting by
torsion these classes are independent on a basis of $\mathcal V(D)$, by
valuation. Quotienting costs at most two dimensions. In particular,
the construction never requires $m$ to be odd.
\end{proof}

Put $e_p(b,c)=(-1)^{B_p(L_b,L_c)}$.
For a real quadratic field $F$ write $\Cl^+_{m_0}(F)$ for its narrow
ray class group modulo $m_0\mathcal O_F$.

\begin{lem}\label{transport}
Let $P,d$ be coprime squarefree products of split primes, $b,c\in \mathcal V(P)$,
$b>1$, $d\in \mathcal V(d)$, and $Pd\mid p+h$. Put $F=\Q(\sqrt b)$.
For $d>1$ suppose each prime dividing $d$ exceeds $C_h\sqrt P$
for a sufficiently large constant $C_h$. There is a function $g$ on $\Cl^+_{16P}(F)$
with $|g|\le1$ and a character $\xi$ on $\Cl^+_{16Pd}(F)$ such that
\[
 e_p(b,cd)=g([\mathfrak p]_{16P})\xi([\mathfrak p]_{16Pd})
\]
for every prime $p\nmid 2h$ with $Pd\mid p+h$ and either prime
$\mathfrak p$ above it. Both $g$ and $\xi$ are fixed for the given
$h,P,b,c,d$. At each $q\mid d$, evaluation of $\xi$ on principal
ideals with totally positive generators congruent to one modulo
$16Pd/q$ and of norm one modulo $q$ gives the nontrivial quadratic
character on the norm-one residue group. For $d=1$ take $\xi=1$.
\end{lem}

\begin{proof}
The class group condition gives $(\zeta)=J^2\prod_{q\mid b}\mathfrak q$
for one of the chosen $J$. Write $2t\zeta$ in $\Z[\sqrt{-h}]$
and cancel common factors in the norm equation. This gives
\[
 A^2+hS^2=bH^2,\quad (A,S,H)=1,\quad H\mid 2t\Nm J,\quad
 |A|+|S|\ll_h\sqrt b .
\]
Indeed the class of $\prod_{q\mid b}\mathfrak q$ is a square,
so choose $J$ in the inverse of a square-root class. Its norm enters
the equation by taking the norm of $2t\zeta$. The exclusions make
$H$ a unit at all the split primes under consideration. Also $S\ne0$
since $b>1$ is squarefree. At $\ell\mid b$, divisibility of either
$A$ or $S$ would force divisibility of both, contradicting
$v_\ell(bH^2)=1$. Fix this choice once for $b$.

The covering conics for $L_b$ are
\[
 bz^2-y^2=ht_0^2,\qquad z^2-x^2=(m/b)t_0^2,\qquad
 y^2-bx^2=pt_0^2.
\]
Take a primitive integral solution $Y^2-bU^2=pT^2$ on the last conic.
Put $\alpha=Y+U\sqrt b$ and $C=AY+bHU+hST$. By Hasse--Minkowski
and weak approximation on this soluble conic we can take $T$ a unit
at $2Pdp$. At $\ell\mid b$ choose $i^2=-h$ with
$i\equiv-A/S\bmod\ell$ and impose $Y/T\equiv i$. At $p$ choose
the branch of $\alpha$ having valuation one. In both cases use the
local chart $U=T=1$. At 2, $b$ is a square in $\Q_2$.
Take $T=1$ and the two factors $Y\pm U\sqrt b$ equal to $1,p$,
giving integral coordinates since $p$ is odd. At $q\mid Pd$, $q\nmid b$,
require $C$ a unit. Indeed in the ternary form $y^2-bx^2+ht_0^2$
modulo $q$, the points $P_0=(A,-H,S)$ and $R=(Y,U,T)$ are isotropic
and their associated symmetric bilinear form takes value $C$ on
this pair. Avoiding one projective point suffices
among at least $q-1$ choices on the affine conic.

We use Cassels' tangent formula \cite[Lemma 7.4]{Cas} in the
coordinates of \cite[\S3.2, (3.9)--(3.10)]{SS}. In the root order
$0,-p,-m$, the $j$th conic omits the $j$th coordinate among $x,y,z$.
For the second argument $L_d$ the first and third tangents are
\[
 T_1=bHz-Ay-hSt_0,\qquad T_3=Yy-bUx-pTt_0.
\]
The first tangent is taken at $(z,y,t_0)=(H,A,S)$ and the third at
$(y,x,t_0)=(Y,U,T)$. Each cuts twice its point on the conic, hence
twice the corresponding fibre divisor on the covering. The middle
conic has the rational point $(z,x,t_0)=(1,1,0)$, but its tangent
pairs with the trivial second coordinate. Thus the sign is the product
of $(T_1T_3,d)_v$ at local covering points. A common denominator or
projective scaling contributes trivially because the product of the
three coordinates of $L_d$ is a square. Rational scalar choices in
the tangent forms cancel by reciprocity.
We may perturb points away from tangent zeros. At infinity and primes
dividing $2hp$ the second argument is square. At other primes away
from $bd$ both tangent conics are unimodular and their projections
of a primitive covering point are primitive by the equations. A primitive
isotropic tangent point extends to a hyperbolic pair. In coordinates
$2uv+cw^2=0$ with $c$ a unit, the nonzero tangent coordinate has
even valuation, since either it or the opposite coordinate is a unit.
This also applies when $m$ has repeated factors.

At $\ell\mid b$ put $t_0=1$, take $z+x$ a unit and $z-x=(m/b)/(z+x)$,
and lift $y\equiv-i$. Then $T_3\equiv2hT$. With $P_\pm=A\pm iS$,
\[
 T_1=-\frac{P_+}{2(y-i)}
       \left(\frac{P_- z}{H}-(y-i)\right)^2,\qquad P_+P_-=bH^2 .
\]
Here $P_-\equiv2A$ and $y-i\equiv-2i$ are units, so
$v_\ell(P_+)=1$. Vary $z+x$ within its unit class to avoid the
finitely many tangent zeros. The unit
assertion for $T_3$ uses the prescribed branch $Y/T\equiv i$.
Thus the local sign is $(d/\ell)$, with the same conclusion for
$\ell^2\mid m$.

At $q\mid d$ choose a third
projective isotropic point $W$ distinct from $P_0,R$ with $x\ne0$.
Lift on the third conic and open the second equation with $z\equiv-x$.
Write $D$ here for the bilinear form with matrix
$\operatorname{diag}(1,-b,h)$, so $C=D(P_0,R)$. Then the tangent values reduce to $-D(P_0,W),D(R,W)$.
The Gram determinant gives
\[
 2C D(P_0,W)D(R,W)=-bh\det(P_0,R,W)^2.
\]
The three points are independent since a line meets this smooth
conic in at most two points. The sign here is $(2bhC/q)$. This
calculation works even at an old prime outside $b$ dividing $S$.
Since $(2h/d)=1$ by admissibility and reciprocity and
$(d/b)=(b/d)$, multiplication gives $e_p(b,d)=(C/d)$.

The lower bound on the primes of $d$ is used now to ensure
$q\nmid S$ by $0<|S|\ll_h\sqrt b$. For $q\mid d$ put $z_q=(\alpha/T)/((A-H\sqrt b)/S)$ in the residue
algebra. Both numerator and denominator have norm $-h$ there and
$\Nm(1-z_q)=2C/(hST)$. On the cyclic norm-one group let $\theta_q$
be its quadratic character. For $z\ne1$ in that group,
\[
 \leg{\Nm(1-z)}q=\leg{-1}q\leg bq\,\theta_q(z).
\]
In the split case substitute $(a,a^{-1})$, giving norm $-(1-a)^2/a$.
In the field case $z^q=z^{-1}$ gives $(1-z)^{q-1}=-1/z$, so the
$(q-1)/2$ power of the norm is $(-1)^{(q+1)/2}z^{(q+1)/2}$.

Suppose $\mathfrak p,\mathfrak p'$ above primes $p,p'$ satisfying
the hypotheses of the lemma have the same base class. Write
$(\gamma)=\mathfrak p'/\mathfrak p$ with $\gamma$ totally positive
and $\gamma\equiv1\bmod16P$.
Then $\Nm\gamma=p'/p\equiv1\bmod d$. In choosing the first solution
also take $T$ a unit at $p'$ (use splitting there), and avoid
$z_q=1,\gamma^{-1}$ at each $q\mid d$. This removes at most two
points. We have $(\alpha)=\mathfrak p\mathfrak a^2$ with $\mathfrak a$
coprime to $2Pdpp'$. Indeed an odd prime dividing $T$ is prime to $b$
and cannot divide both $Y,U$. It splits and contributes on just one
branch. Thus $(\gamma\alpha)=\mathfrak p'\mathfrak a^2$ is integral,
and the congruence at 2 keeps $\gamma\alpha$ in $\Z[\sqrt b]$.
Its norm is $p'T^2$. The one-branch support at every prime dividing
$T$ still prevents a common divisor of the new coordinates with $T$.
This also covers $p=p'$ with the two conjugate branches exchanged. At primes dividing $P$ its residues are unchanged.
This preserves the old sign $e_p(b,c)$ even for overlapping $b,c$.
At $\ell\mid b$ the displayed square factorization fixes the squareclass
of $T_1$ and the unit residue fixes $T_3$, and at $\ell\mid c$ outside
$b$ the Gram calculation uses only $C\bmod\ell$. The ratio of the
new signs is $\prod_{q\mid d}\theta_q(\gamma)$.

For $d=1$ the old sign therefore factors through the base classes.
For $d>1$ let $\mathcal U$ be the totally positive units of $F$
congruent to one modulo $16P$. The narrow ray exact sequence gives
\[
 \ker(\Cl^+_{16Pd}(F)\to\Cl^+_{16P}(F))
  \simeq (\mathcal O_F/d\mathcal O_F)^\times/
                         \operatorname{im}(\mathcal U).
\]
We use the convention sending a residue to the ideal of a positive
lift congruent to one modulo $16P$. Extend each $\theta_q$ to
the full local residue unit group. Their product kills $\mathcal U$. Indeed each such unit has norm one, and the same calculation with
$\mathfrak p'=\mathfrak p$ and that unit as $\gamma$ gives ratio one.
Such a prime $p\equiv-h\bmod Pd$ exists by Dirichlet's theorem.
Extend the resulting kernel character to the finite abelian ray group
with values in $\mathbf C^\times$. By bilinearity
$e_p(b,cd)=e_p(b,c)e_p(b,d)$, so division by this character leaves a
function on the base classes, set to zero on unused classes. The CRT
with positive representatives realizes each individual norm-one test.
The extension need not be quadratic.
\end{proof}

\section{An average of products at a common prime}\label{averaging}
Fix an integer $k\ge1$. Throughout put $L=\log X$, $B=\log L$,
$\theta=10^{-6}2^{-k}$ and $H_*=500(k+1)$. Constants may depend on
$h,k$ and a fixed smooth weight $w$ supported in $(1/3,2)$.

\begin{lem}\label{signed}
Let $P,d$ be coprime squarefree split products at most $X^\theta$,
$b_i,c_i\in \mathcal V(P)$, $b_1>1$, and $d\in \mathcal V(d)$ with $d>1$.
Require each prime dividing $d$ to exceed
$\max(\exp(B^3),P^{H_*})$. Let $e\le X^\theta$ be squarefree
and coprime to $2hPd$. For every $A>0$ we have
\[
 \sum_{P,\mathbf b,\mathbf c,d,e}
 \left|\sum_{Pde\mid p+h}w(p/X)\log p\,
 e_p(b_1,c_1d)\prod_{i=2}^k e_p(b_i,c_i)\right|\ll_A XL^{-A}.
\]
The outer terms may be weighted by any fixed powers of $L$ and
$\tau(Pde)$, where $\tau$ is the divisor function.
\end{lem}
\begin{proof}
Fix $P,\mathbf b,\mathbf c$. The totally real field
$M=\Q(\sqrt{b_1},\dots,\sqrt{b_k})$ has degree $n\le2^k$
and $|D_M|\le(16P)^n$ by the conductor--discriminant formula.
For a prime satisfying the congruences, $(b_i/p)=1$ for all $i$
by the reciprocity calculation in Lemma~\ref{dimension}. Thus $p$
splits completely. Average over its $n$ primes in $M$, taking ideal
norms to the respective quadratic subfields. For $b_i=1$
use the constant one. By Lemma~\ref{transport} each other base
function expands on at most $O(P^4)$ narrow ray characters with
coefficients of modulus at most one. Indeed the residue group
has size at most $(16P)^2$ and the quadratic class number is
$O(\sqrt P\log(2P))$ by Minkowski and divisor summation.
The narrow class number is at most twice the ordinary one.
The first factor also has one chosen extension character for $d$.
Retain a fixed tuple of base character indices throughout the sum
over $d$. The expansion coefficients may vary with $d$.

Extend the character expressions to all degree-one prime ideals
in the support with the indicator $\Nm\mathfrak p\equiv-h\bmod Pde$.
Indeed $M/\Q$ is Galois and primes in the support are away from
$2Pde$ for large $X$, so a degree-one prime occurs only over a
completely split prime. We used the pairing formula only where the
indicator is one. Now expand this indicator by normalized Dirichlet
orthogonality along the absolute norm.

Fix the character modulo $P$, with total absolute weight one over
those choices. Keep the character $\chi_d\bmod d$ and replace the character modulo
$e$ by its primitive inducer $\psi$ of conductor $f\mid e$.
For $d\asymp Q$, $f\asymp J$ (including $f=1$), the family indexed
by $(d,\chi_d,f,\psi)$ has $O((QJ)^2)$ members. Its Hecke characters are
the product of the fixed base characters pulled back by relative norms,
the extension for $d$ pulled back from $\Q(\sqrt{b_1})$, and the three
Dirichlet characters pulled back by the absolute norm. After the
triangle inequality, combining repetitions over $e$ gives weight at most
\[
 \frac1{\varphi(d)}
 \sum_{\substack{e\le X^\theta\\ f\mid e}}\frac1{\varphi(e)}
 \ll \frac{L}{\varphi(d)\varphi(f)}\ll\frac{L^C}{QJ}.
\]
In this section $C$ denotes a fixed exponent that may change.

For clarity, the characters for these fixed base indices are nonprincipal
and distinct as $d$, the character modulo $d$, and the primitive
character modulo $f$ vary. At a prime dividing $d$ lift the norm-one
test of Lemma~\ref{transport} to $M$ by the surjective residue norm
of an unramified algebra, since $q\nmid 2P$ and all field
discriminants are supported on $2P$. For each residue field downstairs choose
one component upstairs, lift by the surjective finite field norm
there, and use one on all remaining components. This works also for
even relative degree, when embedding the element diagonally could
kill the quadratic sign. Its absolute norm is one locally, so all
rational twists are trivial on it. Use CRT and positivity to take the
other residues equal to one. This proves nonprincipality and distinguishes different $d$ by a prime
of their symmetric difference, even if the other rational conductor
contains that prime. With $d$ fixed the extension
cancels in a quotient, and surjectivity of the absolute residue norms
distinguishes all remaining rational twists. The finite conductors
divide $16Pdf\mathcal O_M$. Take the primitive inducing Hecke
characters, unchanged on the degree-one primes in the support.
Replacing these sums by full ideal von Mangoldt sums costs
$O(QJ\sqrt X L^C)$ with weights. Every added term lies over a
rational prime at most $\sqrt{2X}$, and each such prime costs
$O_k(L)$ per character.

We give the uniform large sieve argument. Set $U_0=X^{.002}$.
For $U_0/2\le T\le 4X$ and arbitrary ideal coefficients,
\begin{equation}\label{ls}
 \sum_\chi\left|\sum_{T\le\Nm\mathfrak a<2T}
                 a_{\mathfrak a}\chi(\mathfrak a)\right|^2
 \ll T L^C\sum_{\mathfrak a}|a_{\mathfrak a}|^2 .
\end{equation}
Use duality with a fixed nonnegative smooth majorant of the norm
interval, supported away from zero. The diagonal Gram entries are
$O(TL^C)$ since the number of ideals of norm $r$ is at most $\tau_n(r)$,
the $n$-fold divisor function. Off the diagonal the quotient character
has nonprincipal primitive part and discriminant times conductor norm
at most $(C_k P^2(QJ)^2)^n$. In Mellin inversion shift to
$\Re s=-.01$. The primitive factor is entire. The Hecke functional equation
\cite[Ch.~VII, \S8]{Neu}, in the normalization of
\cite[Theorem 10.7.2]{Pau}, costs the conductor-discriminant
product to the power $.51$. The dual series is bounded by
$\zeta(1.01)^n$, and Stirling's formula applies uniformly to the
finitely many archimedean types. This bounds the primitive factor by
$(C_k P QJ)^{1.02n}(1+|\Im s|)^{O_k(1)}$.
Removed Euler factors cost at most
$O_{k,\epsilon}(X^\epsilon(P(QJ)^2)^{.01n})$, by bounding each
local factor by twice the underlying prime ideal norm to the power
$.01$ and absorbing $2^{n\omega(2Pdd'ff')}$ into $O_{k,\epsilon}(X^\epsilon)$.
Rapid decay gives
a bound $O_{k,\epsilon}(X^\epsilon(PQJ)^{1.1n})$ per entry.
Taking $\epsilon=.001$, the exponent in the off-diagonal row sum
is at most
\[
 .001+3.3n\theta+4\theta\le .0010053<.0015<.002.
\]
This proves \eqref{ls} by the row sum bound. The same shift applies
to single nonprincipal sums with smooth weights and an optional
logarithm. At scale $Y$ write $\log r=\log Y+\log(r/Y)$ and
incorporate the second term into the test function.

On ideals use Vaughan's identity, with cutoffs by norm,
\[
 \Lambda=\Lambda_{\le U_0}+\mu_{\le U_0}*\log
 -\mu_{\le U_0}*\Lambda_{\le U_0}*1+(\mu_{>U_0}*1)*\Lambda_{>U_0}.
\]
The first term vanishes on the support. The next two terms have a
short factor of norm at most $U_0^2$. Shifting the long sum as above
bounds their weighted contribution by $O(L^C QJ U_0^2 X^{.0015})$.
For the final term use dyadic ranges $T_1,T_2\ge U_0/2$ with
$T_1T_2\asymp X$. Each coefficient sequence has squared norm
$O(T_i L^C)$ by ordinary divisor moments after grouping by integer
norm. For example the number of divisors of $\mathfrak a$ is at most
$\tau(\Nm\mathfrak a)^n$. Separate $w$ by Mellin inversion on the
imaginary axis. The imaginary powers preserve the coefficient norms.
Cauchy--Schwarz over the characters and two uses of \eqref{ls} give
$O(T_1T_2L^C)$ before the weights and $O(XL^C/(QJ))$ including the
weights and dyadic losses.

Finally $P\le(2Q)^{1/H_*}$. For each $P$ the divisor tuples give
at most $P^{2k}$ choices and the base indices contribute $O_k(P^{4k})$.
Summing over $P$ therefore costs $O_k((2Q)^{(6k+1)/H_*})$ in all.
The normalized
average at $P$ costs no further factor. Thus with
$\eta_0=(6k+1)/H_*<.012$ the bound per pair of dyadic ranges is
\[
 L^C(2Q)^{\eta_0}\bigl(QJ\sqrt X+QJ X^{.0055}+X/(QJ)\bigr)
\]
up to a constant. The first two terms have power savings, and for the
last we use $2Q\ge\exp(B^3)$ to save arbitrary logarithmic powers.
For the weighted version, group by $l=Pde$. There are at most
$\tau(l)^{O_k(1)}$ tuples per $l$, and each sum is $O(XL/l)$
trivially. Cauchy--Schwarz with one copy of the unweighted estimate
and the trivially bounded sum with squared weights gives the result.
This same argument permits divisor weights in the smooth
Bombieri--Vinogradov estimate used below \cite[Ch.~17]{IK}.
\end{proof}

\section{From a signed sum to a moment}\label{recursion}
We prove Theorem~\ref{main} for positive integers $k$, which suffices
by rounding up. Fix a prime $p$ and pull the pairing back to divisor
spaces. Their dimension always refers to the formal space, even if
its map into $V_p$ has a kernel.

\subsection{Adding a block}
Suppose we have used a product $P$ of split primes dividing $m$.
Use $a=\dim \mathcal V(P)$ and $Z$ for the radical size on this space.
Add $N$ distinct new split primes dividing $m$, of which $w_0$
are at most $P^{H_*}$. Suppose all new primes exceed $\exp(B^3)$.
Write $r$ for the dimension increment and $T$ for the admissible
space on the remaining $N-w_0$ primes. Then
\[
 t=\dim T\ge N-w_0-c_h,\qquad t\le r\le N .
\]
Let $S$ count old radical vectors orthogonal to $T$ and let $Z'$
denote the enlarged radical size. To see the dimension bound, call
the enlarged space $W$, the old one $O$, and the radicals $A$ and $R$
respectively. Write $s=\log_2 S$. Restriction against $T$ on $R$ has
kernel of dimension $s$, so $s\le\dim R\le s+t$. Pairing $R$ with
$W$ maps $R$ into the annihilator of $A+O$ in $W^\vee$ by alternation.
The kernel is $R\cap A=O\cap A$, of dimension at most $s$. Thus
\[
 \dim R\le s+\dim W-\dim(A+O)
         \le 2s+r-\dim A.
\]
In cardinalities this gives
\[
 Z'\le 2^r S^2/Z,\qquad 2^{-t}\le S/Z\le1 .
\]
Orthogonality first on $\mathcal V(P)$ and then on $T$ gives
\[
 Z=2^{-a}\sum_{b,c\in \mathcal V(P)} e_p(b,c),\qquad
 S=2^{-t}Z+1-2^{-t}+E,\quad
 E=2^{-a-t}\!\!\sum_{\substack{1\ne b\in \mathcal V(P),\,c\in \mathcal V(P)\\1\ne d\in T}}e_p(b,cd).
\]
In the second identity the contribution of $d=1$ is $2^{-t}Z$,
and $b=1,d\ne1$ contributes $1-2^{-t}$. For $u\le x\le1$ with
$u=2^{-t}$, the secant inequality reads
\[
 x^{2k}\le u^{2k}+(x-u)\sum_{i=0}^{2k-1}u^i.
\]
It is valid also for $u=1$. Take $x=S/Z$, multiply by $2^{kr}Z^k$,
and use $(1-u)\sum_{i<2k}u^i=1-u^{2k}$. We obtain
\begin{align}
 (Z')^k&\le 2^{kr-2kt} Z^k+
 2^{kr}(1-2^{-2kt}) Z^{k-1}+F,\label{secant}\\
 F&=2^{kr}\left(\sum_{i=0}^{2k-1}2^{-it}\right)Z^{k-1}E.\notag
\end{align}
For $t=0$ use $E=0$ directly. Expanding $Z^{k-1}$ by the first
identity is essential. It gives precisely the $k$ signs in
Lemma~\ref{signed}, even though all pairings involve the same $p$.

Start with $N_0$ initial primes and $Q_k=A_k=2^{kN_0}$. At each
step set
\[
 \rho=2^{1+kr-2kt},\qquad I=2^{kr+2k(k-1)t},\qquad
 Q'_k=I+\rho Q_k+F,\quad A'_k=I+\rho A_k.
\]
Indeed $Z^{k-1}\le 2^{-2kt} Z^k+2^{2k(k-1)t}$ by splitting at
$Z=2^{2kt}$. Applying this only to the second term of \eqref{secant}
proves $Q_k\ge Z^k$ pointwise at every stage. Thus $Q_k$ is nonnegative
even before any sieve removes extra divisors. After $s$ steps,
with indices $1,\dots,s$, the exact expansion is
\begin{equation}\label{signed-chain}
 Q_{k,s}-A_{k,s}=\sum_{j=1}^s F_j\prod_{i=j+1}^s \rho_i .
\end{equation}
Only the later multipliers occur. On expanding the powers in $F_j$
all coefficients depend just on the selected divisors. If $D$ is
their total product, then
$A_{k,s}\le(s+1)2^{s+2k^2\omega(D)}$ by expanding the affine recursion
and using $r,t\le N$ at each step. These bounds do not replace the
signed terms by their absolute values.

\subsection{A model for the coefficients}
Let $c_0=\lceil1000/\theta\rceil$, $c_0\le c\le B$, and $u=X^{1/c}$.
Independently include each split prime $q\le u$ with probability
$1/(q-1)$. Denote the resulting law of the product by $\mathbb P_u$.
Partition backwards from $\log\log u$ into full intervals of fixed
length $K_0$ in the $\log\log$ coordinate, stopping before a left
endpoint would fall below $3\log B$. The remainder at the bottom
is the initial block. Include the right endpoint of each block and exclude its left endpoint. Process upwards. We claim
\begin{equation}\label{model}
                       \E_u A_k^2\ll_{h,k}1 .
\end{equation}
No assumption of independence of pairing entries is used.

At the lower prime endpoint $x$ of a block put
$v=\log P/\log x$, $s_q=\log(\log q/\log x)$, $w_q=e^{s_q-K_0}$
and let $I_q$ mark inclusion. At its upper endpoint
$v'=e^{-K_0}v+\sum w_qI_q$. The near primes have $e^{s_q}\le H_*v$.
By Mertens' theorem in fixed progressions the sum of inclusion
probabilities is $K_0/2+O_h(1)$. The near portion has log-log length at most
$\log^+(H_*v)$ (zero for $v=0$), so its sum is
$O_{h,k}(1+\log(1+v))$. Also $\sum w_q/(q-1)\ll1$, uniformly in
$K_0$, by summing $\log q/(q-1)$ up to $x^{\exp K_0}$ and dividing by
$e^{K_0}\log x$.
Since $\rho\le2^{1+2kc_h+k(2w_0-N)}$, each far prime contributes a
factor $1+(4^{-k}e^{w_q}-1)/(q-1)$ to the product upper bound for
the conditional expectation of $\rho^2e^{v'}$. A near prime replaces
$4^{-k}$ by $4^k$. Use $\log(1+y)\le y$ and
$4^{-k}e^{w_q}-1=-(1-4^{-k})+O(w_q)$ for $0\le w_q\le1$.
Thus, for constants independent of $K_0$,
\[
 \E[\rho^2 e^{v'}\mid P]\le
 C\exp\{-(1-4^{-k})K_0/2+C\log(1+v)+e^{-K_0}v\}\le e^v/4
\]
on choosing $K_0$ large, since
$C\log(1+v)-v/2$ is bounded above for $v\ge0$. Also $\E[I^2e^{v'}\mid P]\ll_{h,k,K_0}
e^{e^{-K_0}v}$ by the same product with $I\le2^{O_k(N)}$.
At any endpoint $\E e^v\ll1$ since
$\sum_{q\le x}\log q/(q-1)\ll\log x$.
The current $A_k$ is determined by $P$ at this endpoint. Squaring
the affine recursion with $(a+b)^2\le2a^2+2b^2$ and using
$\E e^{e^{-K_0}v}\le\E e^v$ gives
$\E[(A'_k)^2e^{v'}]\le C'+\tfrac12\E[A_k^2e^v]$.
The initial expectation is $B^{O_{h,k,K_0}(1)}$ by the product bound
up to log-log height $3\log B+K_0$. At least
$(B-4\log B)/K_0-1$ blocks follow, proving \eqref{model}.

\subsection{Sifting the remaining primes}
Take $X/2<p\le X$, $\delta=\theta/10$ and
$c=c_0,2c_0,4c_0,\ldots\le B$. Use the first $c$ for which the product
$D$ of all split primes $q\le u=X^{1/c}$ dividing $m$ satisfies
$D\le X^\delta$. If no such $c$ exists, the product of distinct prime
factors up to $v=X^{2/B}$ exceeds $X^\delta$. With
$\lambda=\log B/(2\log v)$, expanding a positive divisor sum bounds
the exceptional count among $m\le 2X$ by
\[
 2X^{1-\delta\lambda}\prod_{q\le v}(1+(q^\lambda-1)/q)
 \le 2X\exp\{-\tfrac\delta4 B\log B+O(\sqrt B\log B)\}.
\]
Here $q^\lambda-1\le\lambda\sqrt B\log q$. Lemma~\ref{dimension}
gives $Z_h(p)\ll_h\tau(m)$, so Cauchy--Schwarz and fixed divisor
moments absorb the exceptional set with arbitrary logarithmic saving.

On a selected layer, the rank of the full form is at least that
of its pullback to $\mathcal V(D)$. The dimension difference is bounded above
by $c+O_h(1)$ by Lemma~\ref{dimension}, counting the factors above $u$.
Thus $Z_h(p)^k\ll_{h,k}2^{kc}Q_k(p,D)$.
On the first layer or when $D>X^{\delta/2}$ use $a_*=1$.
Otherwise failure of the preceding layer supplies a squarefree product
$a_*\mid m$ of split primes in $(u,u^2]$, stopping as soon as
$X^{\delta/2}<a_*\le X^{\delta/2}u^2$. Indeed the product up to $u^2$
exceeded $X^\delta$, while $D\le X^{\delta/2}$. Allow all such witnesses.

For fixed $D,a_*$ impose $Da_*\mid m$. Let $\mathcal P$ be the
product of split primes up to $u$ outside $D$. Majorize the condition
$(m,\mathcal P)=1$ by
\[
 \left(\sum_{r\mid(m,\mathcal P),\,r\le R}\lambda_r\right)^2,\qquad
 R=X^{\theta/6},\quad\lambda_1=1 .
\]
Use a nonnegative smooth weight $w(p/X)\log p$ with $w\ge1$ on
$[1/2,1]$. More explicitly the contribution with this log weight is
bounded, up to a constant, by
\[
 2^{kc}\sum_{D,a_*}\sum_{Da_*\mid p+h}
 w(p/X)\log p\, Q_k(p,D)
 \left(\sum_{\substack{r\mid(p+h,\mathcal P)\\r\le R}}\lambda_r\right)^2 .
\]
On the right we have dropped the first-success condition and $D$
need no longer exhaust the small split prime divisors. Every original
term occurs with at least one witness and sieve factor one. All extra
terms are nonnegative by the pointwise bound for the pairing on the
chosen $D$. Only now do we expand \eqref{signed-chain}.
For density $g(r)=1/\varphi(r)$ on squarefree divisors, the Selberg
minimum of $\sum_{r,s}\lambda_r\lambda_s g([r,s])$ equals $1/G$,
where
\[
 G=\sum_{\substack{r\mid\mathcal P\\r\le R}}\prod_{q\mid r}(q-2)^{-1}.
\]
Indeed set $j(r)=\prod_{q\mid r}(q-2)$ and
$y_l=\sum_{l\mid r}\lambda_r g(r)$. The form is $\sum_l j(l)y_l^2$
and $\sum_l\mu(l)y_l=1$. Equality takes $y_l=\mu(l)/(Gj(l))$,
giving $|\lambda_r|\le \prod_{q\mid r}(q-1)/(q-2)$ by inversion.
The ratio of $G$ to its untruncated Euler product is the probability
that the selected product outside $D$ is at most $R$. Its expected
logarithm is at most
$\sum_{q\le u}\log q/(q-1)\le(1+o(1))\log u<\frac12\log R$.
Markov's inequality now gives $1/G\le2\prod_{q\mid\mathcal P}(1-g(q))$.

In the expansion $D,a_*,[r,s]$ are pairwise coprime by the ranges
and by the exclusions in $\mathcal P$. The modulus $l=Da_*[r,s]$ is at most
$X^{3\delta/2+2/c_0+\theta/3}<X^\theta$. Each signed term has
$Pd\mid D$, with the earlier $P$ and its far divisor $d$ as in
Lemma~\ref{signed}. Apply that lemma with $e=l/(Pd)$.
For the deterministic term use Bombieri--Vinogradov with residue $-h$.
For each $l$ the selections of divisors and moment tuples have
multiplicity at most $L^{O_k(1)}\tau(l)^{O_k(1)}$.
The squarefree factors are allocated to finitely many divisor sets,
the step giving $F$ has $O(B)$ choices and the block boundaries
are fixed by the layer. Later multipliers have product at most
$2^{O(B)+k\omega(D)}$, and the displayed bound on $A_{k,s}$, the coefficients
in \eqref{secant}, the sieve weights and $2^{kc}$ obey the same
divisor and logarithm bounds. There are $O(\log B)$ layers.
Hence the aggregate error is $O_A(XL^{-A})$.

The remaining main term on this layer is at most a constant times
\[
 X2^{kc}\sum_{D,a_*}\mathbb P_u(D)\,A_k(D)/\varphi(a_*).
\]
Indeed $1/\varphi(D)$ supplies all selected factors and the sieve
supplies the complementary product. Use \eqref{model} for the first
layer. For the later layers, the model probability of $D>X^{\delta/2}$
is $\le\exp(-\delta c\log c/4+O(\sqrt c\log c))$ by the earlier product
argument with exponent $\log c/(2\log u)$. Apply Cauchy--Schwarz
and \eqref{model}. The witness sum over $(u,u^2]$ with weight
$1/\varphi(a_*)$ has bounded total mass by Mertens, and its tail
above $X^{\delta/2}$ is $\le\exp(-\delta c\log c/8+O(\sqrt c\log c))$
using half that exponent. Both bounds are summable over the layers
even after the factor $2^{kc}$. Removing the logarithmic weight and
summing dyadically proves Theorem~\ref{main}.

\section{The rank of the pairing}
\begin{proof}[Proof of Corollary~\ref{normal}]
By Lemma~\ref{dimension} and Theorem~\ref{main} it suffices to prove
the assertion with $a(p+h_i)$ in place of $R_{h_i}(p)$, using the
split primes appropriate to $h_i$. Indeed their absolute difference is at most
$O_{h_i}(1)+\log_2 Z_{h_i}(p)$. This has bounded moments of every
fixed order, since for any $j>0$ and $x\ge1$ we have
$(\log_2 x)^j\ll_j x$. Theorem~\ref{main} with $k=1$ suffices.

Here are details of the moment argument on a prime sample, in the
spirit of \cite{GS}. Delete the fixed primes dividing
$2\prod h_i\prod_{i<j}(h_i-h_j)$ as well as all fixed exceptional
primes in the definitions. For a fixed moment order $j\ge1$ retain
only $q\le Y=X^{1/(4j)}$. This costs $O_{j,\mathbf h}(1)$ in each
coordinate by the size of the product. Compare the truncated counts
with a model of independent uniform units $u_q\bmod q$, using
$1_{u_q=-h_i}$ for each eligible coordinate at $q$. Each coordinate
has mean and variance $B/2+O_{j,\mathbf h}(1)$ by Mertens in fixed
progressions. Distinct coordinates have bounded covariance because
their selected residues are disjoint at each retained prime and
$\sum_q(q-1)^{-2}<\infty$.

For any fixed real linear combination, the centered model summands
are independent and bounded, and their absolute moments of order
at least two are $O_{j,\mathbf h}(1/q)$ with constants also depending
on the combination and order. Thus the normalized moments converge
to the Gaussian moments, by expanding and grouping equal primes.
A singleton gives zero and a block of size at least three leaves
fewer than half as many blocks. The variance limit is the sum of
squares of the coefficients.

For each power up to $j$, expand the centered sums into products
of indicators and constants. Nonzero products prescribe one reduced
residue modulo a squarefree integer at most $Y^j$. For a given
modulus there are $O_{j,r}(1)$ assignments for the indicators retained
in the product, and the summed absolute contribution of constant
factors is $O_{j,r}((1+B)^j)$ for fixed coefficients. Thus the
Bombieri--Vinogradov theorem transfers these moments with error
$o(1)$ after division by the prime count. Finitely many excluded
prime parameters cost $o(1)$ as well. To remove the truncation for
a moment of order $j$, use the same argument through order $2j$ at
cutoff $X^{1/(8j)}$. The normalized discrepancy is deterministically
$O_{j,\mathbf h}(B^{-1/2})$ and the higher model moment bounds the
error by H\"older. The same argument applies to the discrepancy
between the split count and the pairing rank, since its normalized
$L^{2j}$ norm is $O_{j,\mathbf h}(B^{-1/2})$. By polarization we obtain
all mixed moments. Gaussian moment determinacy and the Cram\'er--Wold
criterion give the stated weak convergence.

For the unnormalized mean and covariance take a fixed truncation
through the second moment. The transfer error is $o(1)$ even before
normalization by powers of $B$, by the arbitrary logarithmic saving.
Each coordinate changes by a bounded amount in $L^2$ on removing
the cutoff and passing to the pairing rank. This costs $O_{\mathbf h}(1)$
in the mean and $O_{\mathbf h}(\sqrt B)$ in each covariance by
Cauchy--Schwarz, since the truncated standard deviations are
$O_{\mathbf h}(\sqrt B)$.
\end{proof}

\section{The two-isogenous family}\label{quotient}
We prove Corollary~\ref{isog} with a local bound on $j_h(p)$.
Let $H$ be the matrix over $\F_2$ with columns indexed by primes
$\ell\mid h$ and rows by odd primes $q\mid p+h$ with
$\leg{-h}q=1$. Set
\[
 H_{q,\ell}=\tfrac12\bigl(1-\leg{\ell}q\bigr)\pmod 2,\qquad
 u=\dim_{\F_2}\ker H=\omega(h)-\operatorname{rank} H .
\]
The entries are defined since $(h,p+h)=1$. An empty matrix has rank
zero. We will show that $j_h(p)\le u$. In particular, full column
rank forces equality of $Y_h(p)$ and $Z_h(p)$.

\begin{proof}[Proof of Corollary~\ref{isog}]
Write $t=x+p$. The equation becomes $y^2=t(t-p)(t+h)$.
The isogeny $\phi:E\to D=D_{p,h}$ with kernel generated by $(t,y)=(0,0)$
and its dual $\widehat\phi$ give the standard two-isogeny descent
\cite[Chapter X, \S4]{Sil}. In these coordinates
\[
  D\colon y^2=X(X^2+2(p-h)X+(p+h)^2).
\]
The discriminant of the quadratic factor is $-16ph$. Thus $D[2](\Q)$
has dimension one, and the two isogeny kernels each have two rational
points.

Use Fisher's decreasing filtrations \cite[\S2]{Fis}. Denote their
dimensions by $d_j,d'_j$, with $d_1$ referring to the $\phi$-Selmer
group of $E$ and $d'_1$ to the $\widehat\phi$-Selmer group of $D$.
In the first filtration, levels $2n-1$ and $2n$ are the images in
the $\phi$-Selmer group from $2^{n-1}\phi$-descent on $E$ and
$2^n$-descent on $D$, respectively. Interchange the curves and
isogenies for the second filtration.

Put $z=\log_2 Z_h(p)$ and $d=\dim_{\F_2}S_2(D)$. The exact sequence
in the proof of \cite[Lemma 2.2]{Fis}, applied to $E$ with $n=2$ and
to $D$ with $n=1$, gives
\[
  z+2=d_3+d'_4,\qquad d+1=d'_1+d_2.
\]
Indeed the dimension of the image in $S_2$ minus the rational
two-torsion dimension equals the sum of the indicated two filtration
dimensions minus two. The left and right ranks of Fisher's level-two
pairing agree, so $d_2-d_3=d'_2-d'_3$ by \cite[Theorem 2.1(ii)]{Fis}.
Consequently
\[
  d=z+1+(d'_1-d'_4)+(d'_2-d'_3).
\]

By \cite[Theorem 2.1(i)]{Fis}, $d'_1-d'_2$ and $d'_3-d'_4$ are
ranks of alternating pairings, hence even. Thus
\[
 d-1-z=(d'_1-d'_2)+2(d'_2-d'_3)+(d'_3-d'_4)=2j
\]
for an integer $0\le j\le d'_1-d'_4$. Exponentiating gives the
claimed factor $4^j$.

\smallskip
\noindent\emph{Local bound.}
For the dual descent on $E$ the squareclass map is $t$, with values
$-ph$ at $(0,0)$ and $1$ at infinity. At any prime $q\nmid ph$,
if $v_q(t)<0$ the valuation of the product $t(t-p)(t+h)$ is
$3v_q(t)$. If $v_q(t)>0$ the other two factors are units.
In both cases $v_q(t)$ is even. This includes $q=2$ for odd $h$,
where only the valuation is used. The dual Selmer group is therefore
contained in
\[
 \langle p,-h\rangle\oplus W_h,\qquad
 W_h=\langle\ell:\ell\text{ prime},\ \ell\mid h\rangle
 \subset\Q^\times/\Q^{\times2}.
\]
The $p$-valuation and the real sign give the direct sum. The points
at $x=0,-m$ give $p,-h$. These classes survive every level
of the dual filtration by the Kummer maps
\cite[sequences following Lemma 2.2]{Fis}.

At a row prime $q$ of $H$, both $p$ and $-h$ are local squares.
In fact the local image is trivial. For a unit $t\equiv p\bmod q$,
$t$ is already a square. For any other unit, $(t-p)(t+h)$ reduces
to a nonzero square, and the same holds for $v_q(t)>0$.
If $v_q(t)<0$, $(1-p/t)(1+h/t)$ is a principal unit, so $t^3$
is a square. Here $q$ is odd and the exceptional values $-ph,1$
are squares as well. These tests do not require $v_q(p+h)=1$.
On $W_h$ the resulting conditions are precisely the rows of $H$.
It follows that $d'_1\le 2+u$ and $d'_4\ge2$, proving $j\le u$.

\smallskip
\noindent\emph{Frequency of rank deficiency in $H$.}
For a fixed nontrivial class in $W_h$ take its positive squarefree
representative $b$. The classes $b,-h$ are independent by sign.
Thus the primes
\[
 \mathcal Q_b=\{q\text{ prime}:q\nmid 2h,\ \leg{-h}q=1,\ \leg bq=-1\}
\]
occupy a quarter of the reduced residue classes modulo $8h$ by
quadratic reciprocity. If $b$ belongs to $\ker H$, no member of
$\mathcal Q_b$ divides $p+h$.

Sieve the integers up to $X$ by the primes $q\le w=X^{1/100}$
with $q\nmid2h$. Forbid $0\bmod q$ and, for $q\in\mathcal Q_b$,
also $-h\bmod q$. Write $\nu(q)=1+\mathbf 1_{\mathcal Q_b}(q)$.
For squarefree products $a$ of sieving primes the number in the
forbidden classes at every $q\mid a$ is
$Xg(a)+O(2^{\omega(a)})$, where $g(a)=\prod_{q\mid a}\nu(q)/q$.
Mertens' theorem in fixed progressions gives
\[
 \prod_q(1-g(q))\ll_h(\log w)^{-5/4},\qquad
 \sum_q g(q)\log q=(5/4+o_h(1))\log w,
\]
with both expressions restricted to the sieving primes.

Apply the Selberg square of Section~\ref{recursion}.3 with
$R=X^{1/6}$ and this $g$. In the diagonalization replace the local
factor $q-2$ by $(1-g(q))/g(q)$. Select each sieving prime independently
with probability $g(q)$. The expected logarithm of the product of the
selected primes is at most $\tfrac12\log R$ by the last display.
By Markov's inequality the product is at most $R$ with probability
at least $1/2$, so the minimum is at most $2\prod_q(1-g(q))$. The minimizing weights
satisfy $|\lambda_r|\le\prod_{q\mid r}(1-g(q))^{-1}\le3^{\omega(r)}$.
Hence the total remainder is
\[
 \ll\sum_{r,s\le R}6^{\omega(r)+\omega(s)}
 \ll R^2(\log X)^{O(1)}.
\]
The sifted set therefore has size $O_h(X/(\log X)^{5/4})$.
Add back the primes $p\le w$, sum over $b$ and divide by the number
of prime parameters to get $\mathbb P_X(u>0)\ll_h(\log X)^{-1/4}$.

Finally $Y_h^k-Z_h^k$ lies between zero and
$(4^{k\omega(h)}-1)Z_h^k\,\mathbf 1_{\{u>0\}}$. Apply H\"older's inequality
with exponent $r=1/(4\eta)>1$ to $Z_h^k$ and use
Theorem~\ref{main} at order $kr$. This gives the asserted error
without assuming that either moment has a limit.
\end{proof}

\section*{Scope of the Lean companion}
The \href{https://github.com/Tom-MengTong/lean-math-papers/tree/9d0a6f60481e3587f788a342c6e4992ced8ddaa5/papers/cassels-kernel-moments}{Lean 4 companion}
at commit \texttt{9d0a6f60481e} contains the following checks.
The declaration names below are relative to the namespace
\texttt{CasselsMoments}. The project guide gives build instructions
and \texttt{Audit.lean} lists the axiom queries.

\begin{center}
\small
\begin{tabular}{@{}p{.22\linewidth}p{.72\linewidth}@{}}
\hline
Paper & Lean declarations and hypotheses\\
\hline
\eqref{ratio}, \S\ref{quotient} &
\texttt{Descent.cardinal\_ratio} assumes the stated exactness and equality
of the two kernel orders. \texttt{Descent.isogeny\_comparison} checks the
dimension identity and the order bounds given the filtration data.\\[3pt]
Lemma~\ref{transport} &
\texttt{Local.tangent}, \texttt{Local.gram} and
\texttt{Local.residue\_norm} verify cleared polynomial identities.
\texttt{Local.finite\_split} and \texttt{Local.finite\_inert} verify
the two power identities.\\[3pt]
\S\ref{recursion}.1 &
\texttt{block\_dimensions}, \texttt{decompose} and
\texttt{signed\_products} give the block bound, the binary sums and
the expansion of $Z^{k-1}E$.\\[3pt]
\eqref{secant}, \eqref{signed-chain} &
\texttt{fromForm} constructs a step from a binary alternating form.
\texttt{signed\_secant} and \texttt{Step.bound} take $k=n+1$.
\texttt{pointwise}, \texttt{pointwise\_nonnegative} and
\texttt{expansion} iterate with an initial bound and matching
successive sizes.\\
\hline
\end{tabular}
\end{center}

The arithmetic identifications, local points and ray class transport,
the character averages, the probabilistic and sieve arguments, and the
limiting law are outside the formalization. In Section~\ref{quotient}
the parity argument giving $4^j$, the local matrix bound and the
moment comparison are proved on paper. Theorem~\ref{main} as a
whole remains a paper proof.

\section*{Use of AI tools}
AI tools were used extensively to develop and review the arguments,
prepare the text and finite checks, and write the Lean companion.

\end{document}